\documentclass[11pt, oneside]{amsart}
\usepackage[a4paper,inner=3.0cm,outer=2.5cm,top=2.8cm,bottom=2.8cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[pagebackref]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{aliascnt}
\usepackage[protrusion=true,expansion=false]{microtype}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!45!black,
  citecolor=blue!45!black,
  urlcolor=blue!55!black,
  pdftitle={On a question of Swan, after Popescu},
  pdfauthor={Niels Feld},
  bookmarksnumbered=true
}
\renewcommand*{\backrefalt}[4]{%
  \ifcase #1\relax
  \or {\footnotesize\textup{[p.~#2]}}%
  \else {\footnotesize\textup{[pp.~#2]}}%
  \fi}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}

\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{sublemma}{theorem}

\aliascntresetthe{sublemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\newaliascnt{construction}{theorem}

\aliascntresetthe{construction}
\newaliascnt{notation}{theorem}

\aliascntresetthe{notation}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{sublemma}{Sublemma}{Sublemmas}
\crefname{construction}{Construction}{Constructions}
\crefname{notation}{Notation}{Notations}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\crefname{appendix}{Appendix}{Appendices}
\Crefname{appendix}{Appendix}{Appendices}
\DeclareMathOperator{\Spec}{Spec}

\newcommand{\Z}{\mathbf Z}
\newcommand{\stackstag}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{\textup{Tag~#1}}}
\newcommand{\stmtlink}[2]{\href{#1}{#2}}

\newcommand{\arxivhtml}[3]{\stmtlink{https://arxiv.org/html/#1\##2}{#3}}

\numberwithin{equation}{section}

\numberwithin{figure}{section}

\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=*,itemsep=3pt}
\title[On a question of Swan, after Popescu]{On a question of Swan, after Popescu}
\author[Niels Feld]{Niels Feld\textsuperscript{*}}
\thanks{\textsuperscript{*} See \cref{sec:ai} for the AI disclosure.}
\address{IRMAR, University of Rennes, 263 Avenue G\'en\'eral Leclerc, 35000 Rennes, France}
\email{niels.feld@univ-rennes.fr}
\date{10 December 2026}

\begin{document}
\begin{abstract}
Let $(A,\mathfrak m)$ be a noetherian regular local ring. There exist
a directed set $I$ and a system of regular local rings $(A_i)_{i\in I}$
with an isomorphism
\(
\varinjlim_{i\in I}A_i\xrightarrow{\sim} A.
\)
Each $A_i$ is essentially of finite type over $\mathbf Z$. The maps
$A_i\to A_j$ for $i\leq j$ and the induced maps $A_i\to A$ are local. We follow
Popescu's argument for complete rings. If $A$ is countable and ramified,
we use the cotangent complex to construct an unramified regular local
ring $C$ with a regular parameter $t$ such that $C/tC\simeq A$.
\end{abstract}
\maketitle

\section{Introduction}
\label{sec:introduction}
Swan asked whether every noetherian regular local ring is a filtered
colimit of regular local rings essentially of finite type over
$\mathbf Z$
\cite[Question~(1.2)]{Popescu89}, \cite[Question~1.2]{Popescu19}.
A ring essentially of finite type over a ring $B$ is a localisation
of a finitely generated $B$-algebra.

\begin{theorem}[Regular approximation]
\label{thm:unrestricted-swan-approximation}
Let $(A,\mathfrak m)$ be a noetherian regular local ring. There exist
a directed set $I$ and a system of regular local rings $(A_i)_{i\in I}$
with an isomorphism
\[
                    \varinjlim_{i\in I}A_i\xrightarrow{\sim} A.
\]
Each $A_i$ is essentially of finite type over $\mathbf Z$. The maps
$A_i\to A_j$ for $i\leq j$ and the induced maps $A_i\to A$ are local.
\end{theorem}

Swan's question arose from the Bass--Quillen conjecture
\cite[Problem~IX]{Bass73}. For a regular noetherian ring $R$, the
conjecture asks whether every finitely generated projective module over
$R[T_1,\ldots,T_n]$ is extended from $R$. When $R$ is a field, this
is Serre's problem, solved independently by Quillen and Suslin
\cite{Quillen76,Suslin76}. Lindel proved the conjecture for regular local
rings essentially of finite type over a field \cite{Lindel81}.

Popescu answered Swan's question when $A$ contains a field, when $A$
is unramified of mixed characteristic, and when $A$ is excellent and
henselian \cite[Theorem~(3.1)]{Popescu89}. In the last sentence of
\cite[\stmtlink{https://content.algebraicgeometry.nl/2019-6/2019-6-030.pdf\#page=7}{Theorem~3.8, p.~722}]{Popescu19},
he states the result for all regular local rings of mixed characteristic.
The published proof contains gaps (e.g. on \stmtlink{https://content.algebraicgeometry.nl/2019-6/2019-6-030.pdf\#page=9}{p.~724}). We follow Popescu's proof for complete rings
\cite[Theorem~(3.1) and Lemma~(3.2)]{Popescu89}.
When $A$ is countable and ramified, we construct an unramified regular
local ring $C$ and a regular parameter $t$ such that $C/tC\simeq A$
over $\mathbf Z_{(p)}$ (\cref{lem:unramified-ambient-ring}).
To pass from factorisations to a filtered colimit, we use Popescu's
variant \cite[Lemma~(3.3)]{Popescu89} of a lemma of Artin and Denef
\cite[Lemma~(5.2)]{ArtinDenef83}.

As far as we know, \cite[Theorem~3.8 and Corollary~3.10]{Popescu19} is used in \cite[\stmtlink{https://content.algebraicgeometry.nl/2019-6/2019-6-030.pdf\#page=12}{Proposition~A.2 and Remark~A.3}]{Popescu19}, \cite[\arxivhtml{2611.41079v1}{S3.SS2}{Lemma~3.2} and
\arxivhtml{2611.41079v1}{S3.SS3}{Proposition~3.3}]{JinPurity}, \cite[\arxivhtml{2612.04284v1}{S5.Thmtheorem1}{Proposition~5.1}]{Tursunbaev}, and \cite[\arxivhtml{2611.36727v1}{S9.Thmtheorem4}{Lemma~9.4}]{FeldGersten}; it is mentioned in \cite[\stmtlink{https://arxiv.org/pdf/1912.10932v3\#page=68}{Remark~5.4.6}]{CesnaviciusScholze}, \cite[\stmtlink{https://arxiv.org/pdf/2201.06424v4\#page=12}{Theorem~1.4.6}]{CesnaviciusTorsors}.

\subsection*{Strategy of the proof}
Let $(A,\mathfrak m)$ be a noetherian regular local ring. We use
Popescu's general N\'eron desingularisation theorem
\cite{Popescu86,Popescu90}. Swan's exposition draws on work of Michel Andr\'e and
Tetsushi Ogoma \cite{Swan98}, \cite[\stackstag{07BX}]{Stacks}.
Spivakovsky gave another proof \cite{Spivakovsky99}.
If $A$ contains a field, the theorem applies to the inclusion of the
prime field. In mixed characteristic
$(0,p)$, the homomorphism $\mathbf Z_{(p)}\to A$ is flat,
its generic fibre $A[1/p]$ is regular, and its closed fibre $A/pA$ is
regular if and only if $p\notin\mathfrak m^2$. Since $\mathbf Q$ and
$\mathbf F_p$ are perfect, $\mathbf Z_{(p)}\to A$ is regular precisely when $A$ is
unramified. General N\'eron desingularisation \cite[\stackstag{07GC}]{Stacks}
therefore applies directly in the unramified case.

In mixed characteristic, consider a map $\rho:E\to A$ of $\mathbf Z_{(p)}$-algebras
with $E$ finitely presented. It suffices to factor $\rho$ as $E\to A'\to A$, where $A'$
is regular local and essentially of finite type over $\mathbf Z_{(p)}$,
and $A'\to A$ is local (\cref{sec:finite-presentations}).
The images of the generators of $E$ lie in a countable regular local
subring of $A$ whose inclusion is local
(\cref{lem:small-regular-local-subrings}). We may thus assume that $A$
is countable.

Suppose that $A$ is ramified. Choose a regular system of parameters
$x_1,\ldots,x_d$. Since $p\in\mathfrak m^2$, we may write
$p=\sum_{i,j}a_{ij}x_ix_j$ with $a_{ij}\in A$. Present $A$ as a
quotient of a polynomial $\mathbf Z_{(p)}$-algebra $P$ in countably
many variables. Choose the presentation so that some variables $X_i$
map to the $x_i$ and some variables $Y_{ij}$ map to the $a_{ij}$.
Let $J=\ker(P\to A)$ and let
$c\in J/J^2$ be the class of $p-\sum_{i,j}Y_{ij}X_iX_j$.
We will show that $J/J^2$ is projective and construct an $A$-linear
map $\lambda:J/J^2\to A$ with $\lambda(c)=1$
(\cref{lem:projective-mixed-conormal}).

We first work over the completion $\widehat A$. By the Cohen structure
theorem, we can present $\widehat A$ as a quotient of a complete regular
local ring $T$ in which $p$ is a regular parameter. We lift $P\to\widehat A$
to $P\to T$ so that the image $g$ of $p-\sum_{i,j}Y_{ij}X_iX_j$
generates $\ker(T\to\widehat A)$ and is a regular parameter of $T$.
The induced map
$\psi:(J/J^2)\otimes_A\widehat A\to(g)/(g^2)\simeq\widehat A$
sends $c\otimes1$ to $1$.

The transitivity triangle for $\mathbf Z_{(p)}\to A\to\widehat A$ and
the Tor-amplitude of $L_{\widehat A/A}$ in $[-1,0]$ show that the
differential embeds $\ker\psi$ in the free $\widehat A$-module
$\Omega_{P/\mathbf Z_{(p)}}\otimes_P\widehat A$ even after tensoring
with any $\widehat A$-module. Thus $\ker\psi$ is flat and
Mittag--Leffler. It is countably generated, hence projective
\cite[\stackstag{059X}]{Stacks}. After tensoring with $\widehat A$,
the map $A\to J/J^2$, $1\mapsto c$, is a split injection with
cokernel isomorphic to $\ker\psi$. Faithful flatness gives injectivity over $A$, and
projectivity of the cokernel descends
\cite[\stackstag{05A6},\stackstag{05A9}]{Stacks}. Splitting the
sequence over $A$ gives $\lambda$ and proves that $J/J^2$ is projective.

Let $t$ be an indeterminate. The map $\lambda$ defines a flat deformation
of $A$ over $\mathbf Z_{(p)}[t]/(t^2)$ in which
$p-\sum_{i,j=1}^d Y_{ij}X_iX_j$ maps to $t$. The complex
$[J/J^2\to\Omega_{P/\mathbf Z_{(p)}}\otimes_P A]$ represents
$L_{A/\mathbf Z_{(p)}}$ in degrees $-1,0$. Since both terms are
projective, $\operatorname{Ext}^2_A(L_{A/\mathbf Z_{(p)}},A)=0$, so
we can extend the deformation successively over
$\mathbf Z_{(p)}[t]/(t^n)$ for $n\geq2$
\cite[\stackstag{08QQ},\stackstag{08SP}]{Stacks}.
Let $C$ be the inverse limit of these deformations. By
\cref{lem:projective-conormal-parameter-deformation}, $C$ is noetherian,
$t$ is a nonzerodivisor in its Jacobson radical, and $C/tC\simeq A$.
Since $A$ is regular local, so is $C$, and $t$ is a regular parameter.
Our choice of the deformation modulo $t^2$ gives $p-t\in\mathfrak m_C^2$.
Thus $C$ is unramified (\cref{lem:unramified-ambient-ring}).

If $A$ is unramified, we may take $C=A[t]_{(\mathfrak m,t)}$. It
remains to factor $\rho$. Write
$E=\mathbf Z_{(p)}[U_1,\ldots,U_s]/(f_1,\ldots,f_b)$ and lift each
$\rho(U_i)$ to an element $u_i$ of $C$. Since the relations vanish
modulo $t$, we have $f_j(u_1,\ldots,u_s)=tw_j$ for some $w_j\in C$.
Introduce variables $W_1,\ldots,W_b,T$. The algebra
\[
 \mathbf Z_{(p)}[U_1,\ldots,U_s,W_1,\ldots,W_b,T]/
 (f_j-TW_j)_{1\leq j\leq b}
\]
maps to $C$ by $U_i\mapsto u_i$, $W_j\mapsto w_j$ and $T\mapsto t$.

Since $\mathbf Z_{(p)}\to C$ is regular, this homomorphism factors
through a smooth $\mathbf Z_{(p)}$-algebra $D$ of finite type. Let
$\mathfrak q$ be the inverse image of $\mathfrak m_C$ in $D$. The ring
$D_{\mathfrak q}$ is regular local, and $D_{\mathfrak q}\to C$ is local.
The image $t_0$ of $T$ belongs to $\mathfrak qD_{\mathfrak q}$. It lies outside
the square of that ideal since $t\notin\mathfrak m_C^2$. Thus $t_0$
is a regular parameter. Taking $A'=D_{\mathfrak q}/(t_0)$ gives the
required factorisation of $\rho$
(\cref{sec:finite-presentations}).

\subsection*{Organisation and conventions}
All rings are commutative with identity, subrings contain the identity,
and local rings are nonzero. We denote the maximal ideal of a local
ring $R$ by $\mathfrak m_R$. For a noetherian local ring $R$, let
$\widehat R$ denote its $\mathfrak m_R$-adic completion. A homomorphism
between local rings is local if the inverse image of the maximal ideal
of its target is the maximal ideal of its source. We use the same
notation for a polynomial variable and its image in a quotient.
A \emph{regular parameter} of a regular local ring $(R,\mathfrak m_R)$
is an element of $\mathfrak m_R\setminus\mathfrak m_R^2$. A regular
local ring $(R,\mathfrak m_R)$ of mixed characteristic $(0,p)$ is
\emph{unramified} if $p$ is a regular parameter of $R$, and
\emph{ramified} if $p\in\mathfrak m_R^2$.
For a prime ideal $\mathfrak q$ of a ring $R$, let
$\kappa(\mathfrak q)$ denote the residue field of $R_{\mathfrak q}$.
We write $D(R)$ for the derived category of $R$-modules and $L_{S/R}$
for the cotangent complex of a ring homomorphism $R\to S$, indexed
cohomologically. For $E,F\in D(R)$ and $i\in\mathbf Z$, we write
$\operatorname{Ext}^i_R(E,F)=\operatorname{Hom}_{D(R)}(E,F[i])$.
For integers $a\leq b$, an object $E$ of $D(R)$ has
\emph{Tor-amplitude in $[a,b]$} if
$H^i(E\otimes_R^{\mathbf L}M)=0$ for every $R$-module $M$ and every
$i\notin[a,b]$ \cite[\stackstag{0652}]{Stacks}.

In \cref{sec:small-local-subrings} we construct countable subrings of $A$.
In \cref{sec:mixed-characteristic-approximation} we prove that $J/J^2$
is projective and construct $\lambda$. We construct $C$ in
\cref{sec:parameter-deformation} and prove
\cref{thm:unrestricted-swan-approximation,cor:excellent-regular-approximation}
in \cref{sec:finite-presentations}.

\section{Reduction to a countable ring}
\label{sec:small-local-subrings}

\begin{lemma}[Small regular local subrings]
\label{lem:small-regular-local-subrings}
Let \((A,\mathfrak m)\) be a noetherian regular local ring and
let \(S\subseteq A\) be countable. Then \(S\) lies in a noetherian
regular local subring \(A_0\) of \(A\). We may take \(A_0\) countable
and the inclusion \(A_0\to A\) local.
\end{lemma}

\begin{proof}
Put $d=\dim A$ and choose a regular
system of parameters $x_1,\ldots,x_d$ of $A$ (the empty sequence if
$d=0$). Let $R$ be the subring of $A$ generated by
$S\cup\{x_1,\ldots,x_d\}$. The ring $R$ is countable: each element
is the value of a polynomial with integer coefficients in finitely
many of these generators.
Set $B_0=R_{\mathfrak m\cap R}$. Each element of
$R\setminus\mathfrak m$ is a unit of $A$, so the inclusion $R\to A$
extends to an inclusion $B_0\to A$. The ring $B_0$ is countable because
its elements are represented by fractions with numerator and denominator
in $R$. By construction $B_0$ is local and $B_0\to A$ is local.

Suppose that a countable local subring $B_r$ has been constructed,
for $r\geq0$. For each integer $s\geq1$, each tuple
$\mathbf a=(a_1,\ldots,a_s)\in B_r^s$ and each
$b\in B_r\cap(a_1,\ldots,a_s)A$, choose elements
$z_j(\mathbf a,b)\in A$ ($1\leq j\leq s$) such that
$b=\sum_{j=1}^s a_jz_j(\mathbf a,b)$. Let
\[
 R_r=B_r\bigl[z_j(\mathbf a,b)\mid
 s\geq1,\ \mathbf a\in B_r^s,\ b\in B_r\cap(a_1,\ldots,a_s)A,\
 1\leq j\leq s\bigr].
\]
There are at most countably many pairs $(\mathbf a,b)$ as $s$ varies.
For each pair we adjoin only finitely many elements $z_j(\mathbf a,b)$,
so $R_r$ is countable.
Set $B_{r+1}=(R_r)_{\mathfrak m\cap R_r}$. This ring is again countable,
and both inclusions $B_r\subseteq B_{r+1}\subseteq A$ are local.

Set $A_0=\bigcup_{r\geq0}B_r$ and $\mathfrak m_0=A_0\cap\mathfrak m$.
The ring $A_0$ is countable and contains $S$. Every element of
$A_0\setminus\mathfrak m_0$ is a unit in some $B_r$, so $A_0$ is local
with maximal ideal $\mathfrak m_0$.

Let $I$ be an ideal of $A_0$ generated by finitely many elements
$a_1,\ldots,a_s\in A_0$. We may take $s\geq1$ (including for $I=0$).
Then
\begin{equation}\label{eq:small-local-ideal-contraction}
 IA\cap A_0=I.
\end{equation}
Indeed, given $b\in IA\cap A_0$, take $r$ such that $B_r$ contains
$a_1,\ldots,a_s$ and $b$.
By construction, there are $z_1,\ldots,z_s\in B_{r+1}\subseteq A_0$
such that $b=\sum_{j=1}^s a_jz_j$. The reverse inclusion is immediate.

Let $J$ be an ideal of $A_0$. Since $A$ is noetherian, there are
finitely many $b_1,\ldots,b_v\in J$ generating $JA$. Then
\[
 (b_1,\ldots,b_v)A_0\subseteq J\subseteq JA\cap A_0
 \overset{\eqref{eq:small-local-ideal-contraction}}{=}(b_1,\ldots,b_v)A_0.
\]
Thus every ideal of $A_0$ is finitely generated.
As $\mathfrak m=(x_1,\ldots,x_d)A$, applying
\eqref{eq:small-local-ideal-contraction} gives
$\mathfrak m_0=(x_1,\ldots,x_d)A_0$.
If $d=0$, then $\mathfrak m_0=0$ and $A_0$ is a field. Assume $d>0$.
For $1\leq i\leq d$, if $b\in A_0$ satisfies
$x_i b\in(x_1,\ldots,x_{i-1})A_0$, regularity of $x_1,\ldots,x_d$
in $A$ gives $b\in(x_1,\ldots,x_{i-1})A$, and
\eqref{eq:small-local-ideal-contraction} gives
$b\in(x_1,\ldots,x_{i-1})A_0$. Thus $x_1,\ldots,x_d$ is a regular
sequence generating $\mathfrak m_0$, so $\dim A_0\geq d$.
Krull's height theorem gives $\dim A_0\leq d$. Hence $A_0$ is regular local.
\end{proof}

\section{The conormal module}
\label{sec:mixed-characteristic-approximation}
Fix a prime $p$.

Over a noetherian ring, residue fields detect lower bounds on the
Tor-amplitude of a complex, even when the complex is unbounded.

\begin{lemma}[Lower Tor bounds over a noetherian ring]
\label{lem:residue-fields-detect-lower-bound}
Let $S$ be a noetherian ring, let $E$ be an object of $D(S)$, and
let $a\in\Z$. Suppose
\[
 H^i(E\otimes_S^{\mathbf L}\kappa(\mathfrak q))=0
 \qquad(i<a,\ \mathfrak q\in\Spec S).
\]
Then $H^i(E\otimes_S^{\mathbf L}M)=0$ for every $S$-module $M$
and every $i<a$.
\end{lemma}

\begin{proof}
For an $S$-module $M$, consider the condition
\begin{equation}\label{eq:lower-tor-vanishing}
 H^i(E\otimes_S^{\mathbf L}M)=0\qquad\text{for every }i<a.
\end{equation}
We first prove \eqref{eq:lower-tor-vanishing} for $M=S/\mathfrak q$
by noetherian induction on the closed set $V(\mathfrak q)$. Fix
$\mathfrak q$ and assume \eqref{eq:lower-tor-vanishing} holds for
$M=S/\mathfrak r$ whenever $\mathfrak r\supsetneq\mathfrak q$.
Let $W_0$ be a finitely generated $S$-submodule of
$\kappa(\mathfrak q)/(S/\mathfrak q)$. Lift a finite set of generators
of $W_0$ to $\kappa(\mathfrak q)$ and choose a common denominator
$s\in S\setminus\mathfrak q$. Then $\mathfrak q+(s)$ annihilates $W_0$.
Choose a finite filtration of $W_0$ with successive quotients
$S/\mathfrak r$ \cite[\stackstag{00L0}]{Stacks}. Each $\mathfrak r$
contains $\mathfrak q+(s)$ and thus strictly contains $\mathfrak q$.
The induction hypothesis and the long exact cohomology sequences give
\eqref{eq:lower-tor-vanishing} for $M=W_0$.
It holds for $M=\kappa(\mathfrak q)/(S/\mathfrak q)$ since derived tensor
products and cohomology commute with filtered colimits of $S$-modules
\cite[\stackstag{06Y4},\stackstag{00DB}]{Stacks}. The long exact
cohomology sequence obtained by applying $E\otimes_S^{\mathbf L}-$ to
the short exact sequence of $S$-modules
\[
 0\longrightarrow S/\mathfrak q\longrightarrow
 \kappa(\mathfrak q)\longrightarrow \kappa(\mathfrak q)/(S/\mathfrak q)
 \longrightarrow 0
\]
and the hypothesis on $\kappa(\mathfrak q)$ give
\eqref{eq:lower-tor-vanishing} for $M=S/\mathfrak q$. Every finitely
generated $S$-module has a finite filtration whose successive
quotients are isomorphic to $S/\mathfrak r$ for suitable prime ideals
$\mathfrak r$ of $S$. Since every $S$-module is the filtered colimit
of its finitely generated $S$-submodules,
\eqref{eq:lower-tor-vanishing} holds for every $M$.
\end{proof}

\begin{lemma}[Maps between regular rings]
\label{lem:regular-rings-cotangent-amplitude}
Let $R\to S$ be a homomorphism of noetherian regular rings.
Then $L_{S/R}$ has Tor-amplitude in $[-1,0]$.
\end{lemma}

\begin{proof}
For a field extension $k\subset l$, the cotangent complex
$L_{l/k}$ has cohomology only in degrees $-1,0$. For a finitely
generated extension, choose a transcendence basis, then express
the remaining finite extension as a tower of simple algebraic
extensions. The cotangent complex of a polynomial algebra over $k$ is
concentrated in degree zero. Localising at the nonzero polynomials gives
the same conclusion for a purely transcendental extension.
For a simple algebraic extension $k'\to k'[X]/(f)$ with $f$
irreducible, the cotangent complex is represented by the complex
$[k'[X]/(f)\xrightarrow{\cdot f'}k'[X]/(f)]$ in degrees $-1,0$
\cite[\stackstag{08QX},\stackstag{08SJ},\stackstag{08RB}]{Stacks}.
Applying the transitivity triangle at each step of the tower gives
$H^i(L_{l/k})=0$ for $i\notin\{-1,0\}$ when $l/k$ is finitely generated,
since tensor products over fields are exact. Every field extension $l/k$ is the
filtered union of its finitely generated subextensions $l'/k$, and
$L_{l/k}\simeq\varinjlim_{l'}L_{l'/k}$ by \cite[\stackstag{08S9}]{Stacks},
in $D(l)$, where the colimit of the underlying complexes of abelian
groups carries its induced $l$-module structure.
If $k$ is perfect, each $l'/k$ has a separating transcendence basis; the
subsequent simple algebraic extensions are separable, so their cotangent
complexes are acyclic. Thus $L_{l/k}$ is concentrated in degree zero.

For $\mathfrak q\in\Spec S$, let $\mathfrak p$ be its inverse image
in $R$. The local homomorphism $R_{\mathfrak p}\to S_{\mathfrak q}$
induces the extension of residue fields $k=\kappa(\mathfrak p)\hookrightarrow l=\kappa(\mathfrak q)$.
The kernels of
the quotient homomorphisms $R_{\mathfrak p}\to k$ and $S_{\mathfrak q}\to l$
are generated by regular systems of parameters. Thus $L_{k/R_{\mathfrak p}}$ and
$L_{l/S_{\mathfrak q}}$ are isomorphic in $D(k)$ and $D(l)$, respectively,
to the conormal modules placed in degree $-1$ \cite[\stackstag{08SJ}]{Stacks}.
The transitivity triangle in $D(l)$ \cite[\stackstag{08QX}]{Stacks} for
$R_{\mathfrak p}\to k\to l$ gives $H^i(L_{l/R_{\mathfrak p}})=0$
for $i<-1$, since $l$ is flat over $k$ and $L_{l/k}$ has cohomology
only in degrees $-1,0$. The transitivity triangle for
$R_{\mathfrak p}\to S_{\mathfrak q}\to l$ gives the exact sequence of
$l$-vector spaces
\[
 H^{i-1}(L_{l/S_{\mathfrak q}})
 \longrightarrow H^i(L_{S/R}\otimes_S^{\mathbf L}l)
 \longrightarrow H^i(L_{l/R_{\mathfrak p}}).
\]
We use $L_{S/R}\otimes_S^{\mathbf L}l\simeq
L_{S_{\mathfrak q}/R_{\mathfrak p}}\otimes_{S_{\mathfrak q}}^{\mathbf L}l$ in $D(l)$,
by compatibility with localisation \cite[\stackstag{08SF}]{Stacks}.
For $i<-1$ both outer terms vanish. Apply
\cref{lem:residue-fields-detect-lower-bound} with $a=-1$.
For the upper bound, the cotangent complex is represented by a complex
of projective $S$-modules in nonpositive degrees, so tensoring this
complex with any $S$-module computes the derived tensor product and
preserves the upper bound.
\end{proof}

\begin{remark}
\Cref{lem:regular-rings-cotangent-amplitude} is also a consequence of
Avramov's criterion:
a homomorphism between noetherian regular rings is locally a complete
intersection in his sense by \cite[(5.1)]{AvramovLci}, and its
cotangent complex has flat dimension at most one by
\cite[Theorem~(1.2)]{AvramovLci}.
\end{remark}

\begin{lemma}[Cotangent complex in the unramified case]
\label{lem:unramified-cotangent}
Let $T$ be a noetherian regular $\mathbf Z_{(p)}$-algebra such that $p$ is a
nonzerodivisor on $T$ and $T/pT$ is regular. Then $L_{T/\mathbf Z_{(p)}}$ is
isomorphic in $D(T)$ to $\Omega_{T/\mathbf Z_{(p)}}[0]$, with
$\Omega_{T/\mathbf Z_{(p)}}$ flat over $T$.
\end{lemma}
\begin{proof}
By \cref{lem:regular-rings-cotangent-amplitude} and
\cref{lem:residue-fields-detect-lower-bound} with $a=0$,
it suffices to prove, for every prime ideal $\mathfrak q$ of $T$, that
\[
 H^{-1}(L_{T/\mathbf Z_{(p)}}\otimes_T^{\mathbf L}\kappa(\mathfrak q))=0.
\]
Fix such a prime. The maximal
ideal of the regular local ring $T_{\mathfrak q}$ is generated by a regular
sequence, so
$L_{\kappa(\mathfrak q)/T_{\mathfrak q}}\simeq
(\mathfrak qT_{\mathfrak q}/(\mathfrak qT_{\mathfrak q})^2)[1]$
in $D(\kappa(\mathfrak q))$ \cite[\stackstag{08SJ}]{Stacks}.
The transitivity triangle for
$\mathbf Z_{(p)}\to T_{\mathfrak q}\to\kappa(\mathfrak q)$ gives an exact sequence of
$\kappa(\mathfrak q)$-vector spaces
\[
\begin{aligned}
0\longrightarrow H^{-1}(L_{T/\mathbf Z_{(p)}}\otimes_T^{\mathbf L}\kappa(\mathfrak q))
&\longrightarrow H^{-1}(L_{\kappa(\mathfrak q)/\mathbf Z_{(p)}})\\
&\longrightarrow \frac{\mathfrak qT_{\mathfrak q}}{(\mathfrak qT_{\mathfrak q})^2} .
\end{aligned}
\]
Here we use compatibility with localisation \cite[\stackstag{08SF}]{Stacks}.
If $p\notin\mathfrak q$, then $L_{\kappa(\mathfrak q)/\mathbf Z_{(p)}}\simeq
L_{\kappa(\mathfrak q)/\mathbf Q}$ in $D(\kappa(\mathfrak q))$, with cohomology
only in degree zero since $\mathbf Q$ is perfect.

If $p\in\mathfrak q$, the transitivity triangle for
$\mathbf Z_{(p)}\to\mathbf F_p\to\kappa(\mathfrak q)$ gives an isomorphism of
$\kappa(\mathfrak q)$-vector spaces
$(p)/(p^2)\otimes_{\mathbf F_p}\kappa(\mathfrak q)\simeq
H^{-1}(L_{\kappa(\mathfrak q)/\mathbf Z_{(p)}})$,
where $(p)$ is the ideal of $\mathbf Z_{(p)}$, since
$L_{\kappa(\mathfrak q)/\mathbf F_p}$ is concentrated in degree zero.
For a surjection of rings with kernel $I$, the description of $H^{-1}$ of
its cotangent complex as $I/I^2$ is functorial
\cite[\stackstag{08QL},\stackstag{08RA}]{Stacks}. The commutative square of rings
\[
\begin{tikzcd}
\mathbf Z_{(p)}\ar[r]\ar[d]&\mathbf F_p\ar[d]\\
T_{\mathfrak q}\ar[r]&\kappa(\mathfrak q)
\end{tikzcd}
\]
identifies the last homomorphism of the exact sequence with the
$\kappa(\mathfrak q)$-linear map sending $[p]\otimes1$ to $[p]$ in
$\mathfrak qT_{\mathfrak q}/(\mathfrak qT_{\mathfrak q})^2$.
Since $p$ is a nonzerodivisor on $T_{\mathfrak q}$, the regular local
rings $T_{\mathfrak q}$ and $T_{\mathfrak q}/pT_{\mathfrak q}$ have dimensions
$\dim T_{\mathfrak q}$ and $\dim T_{\mathfrak q}-1$, respectively
\cite[\stackstag{00KW}]{Stacks}. If $p\in(\mathfrak qT_{\mathfrak q})^2$,
the quotient map would induce an isomorphism of their cotangent spaces as
$\kappa(\mathfrak q)$-vector spaces,
contradicting the regularity of both rings.
The last homomorphism is therefore injective, and
\[
 H^{-1}(L_{T/\mathbf Z_{(p)}}\otimes_T^{\mathbf L}\kappa(\mathfrak q))=0.
\]
Hence $L_{T/\mathbf Z_{(p)}}$ has Tor-amplitude in $[0,0]$, that is,
$L_{T/\mathbf Z_{(p)}}\simeq\Omega_{T/\mathbf Z_{(p)}}[0]$ in $D(T)$ with
$\Omega_{T/\mathbf Z_{(p)}}$ flat over $T$.
\end{proof}

\begin{lemma}[The conormal module in the ramified case]
\label{lem:projective-mixed-conormal}
Let \((A,\mathfrak m,k)\) be a countable noetherian regular local ring
of mixed characteristic \((0,p)\) with \(p\in\mathfrak m^2\). Let
\(x_1,\ldots,x_d\) be a regular system of parameters of \(A\), and let
\(a_{ij}\in A\) \((1\leq i,j\leq d)\) satisfy
\[
 p=\sum_{i,j=1}^d a_{ij}x_i x_j .
\]
Let \(P\) be a polynomial \(\mathbf Z_{(p)}\)-algebra in countably many variables,
among them \(X_i\) and \(Y_{ij}\) \((1\leq i,j\leq d)\), and let
\(P\twoheadrightarrow A\) be a surjection of \(\mathbf Z_{(p)}\)-algebras with
\(X_i\mapsto x_i\) and \(Y_{ij}\mapsto a_{ij}\). Put
\(J=\ker(P\to A)\), and let \(c\in J/J^2\) be the class of
\(p-\sum_{i,j}Y_{ij}X_iX_j\in J\). Then:
\begin{enumerate}
\item the complex \([J/J^2\to\Omega_{P/\mathbf Z_{(p)}}\otimes_PA]\), in degrees
\(-1,0\), represents \(L_{A/\mathbf Z_{(p)}}\) in \(D(A)\);
\item the \(A\)-module \(J/J^2\) is projective;
\item there is an \(A\)-linear map \(\lambda:J/J^2\to A\) with
\(\lambda(c)=1\).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The conormal module.}
The $\mathfrak m$-adic completion $\widehat{A}$ is
noetherian regular local, and $A\to\widehat{A}$ is faithfully flat. By
\cref{lem:regular-rings-cotangent-amplitude}, $L_{A/\mathbf Z_{(p)}}$ and $L_{\widehat{A}/A}$
have Tor-amplitude in $[-1,0]$.

Let $\partial:J/J^2\to\Omega_{P/\mathbf Z_{(p)}}\otimes_P A$
be the $A$-linear map sending $f+J^2$ to $df\otimes1$ for $f\in J$.
The $A$-module $\Omega_{P/\mathbf Z_{(p)}}\otimes_P A$ is free, with
basis formed by the differentials of the polynomial variables. The
comparison with the naive cotangent complex
\cite[\stackstag{08R7},\stackstag{08RB}]{Stacks} identifies
$[J/J^2\xrightarrow{\partial}\Omega_{P/\mathbf Z_{(p)}}\otimes_P A]$
with $\tau_{\geq-1}L_{A/\mathbf Z_{(p)}}$ in $D(A)$, with $J/J^2$ in
degree $-1$. Since $L_{A/\mathbf Z_{(p)}}$ has Tor-amplitude in
$[-1,0]$, this truncation is $L_{A/\mathbf Z_{(p)}}$. The distinguished triangle in $D(A)$
\[
 (J/J^2)[0]\xrightarrow{\partial}(\Omega_{P/\mathbf Z_{(p)}}\otimes_P A)[0]
 \longrightarrow L_{A/\mathbf Z_{(p)}}\longrightarrow(J/J^2)[1]
\]
gives, for every $A$-module $M$, an isomorphism of $A$-modules
\[
 H^{-2}(L_{A/\mathbf Z_{(p)}}\otimes_A^{\mathbf L}M)
 \xrightarrow{\sim}\operatorname{Tor}_1^A(J/J^2,M),
\]
because $\Omega_{P/\mathbf Z_{(p)}}\otimes_P A$ is free over $A$.
The Tor-amplitude of $L_{A/\mathbf Z_{(p)}}$ gives
$\operatorname{Tor}_1^A(J/J^2,M)=0$, so $J/J^2$ is flat over $A$.

\emph{A presentation of the completion.}
By the Cohen structure theorem \cite[\stackstag{032A}]{Stacks},
choose a complete DVR $V$ with maximal ideal $pV$ and residue field
$k$, and a local homomorphism $V\to\widehat{A}$ inducing the identity on $k$.
Let $T=V[[X_1,\ldots,X_d]]$. By \cite[\stackstag{032C}]{Stacks}, the ring $T$
is noetherian regular local of dimension $d+1$, with maximal ideal
$\mathfrak m_T=(p,X_1,\ldots,X_d)T$. The homomorphism
$T\to\widehat A$ extending $V\to\widehat A$ and sending $X_i$ to the
image of $x_i$ is surjective. Indeed, for every integer $s\geq0$, the
monomials of degree $s$ in the $x_i$ generate
$\mathfrak m^s\widehat A/\mathfrak m^{s+1}\widehat A$ over $k$. By
choosing coefficients in $V$ for successive degrees $s$, we express
any element of $\widehat A$ as the value of a formal power series.

Since $P$ is a polynomial algebra and $T\to\widehat{A}$ is surjective, there is
a homomorphism of $\mathbf Z_{(p)}$-algebras $\theta:P\to T$ lifting $P\to A\to\widehat{A}$
with $\theta(X_i)=X_i$ for $1\leq i\leq d$. Put
$g=\theta\bigl(p-\sum_{i,j}Y_{ij}X_iX_j\bigr)$. Then
\[
 g\in\ker(T\to\widehat{A}),\qquad
 g+\mathfrak m_T^2=p+\mathfrak m_T^2\neq0.
\]
Thus $g$ is a regular parameter of $T$, and $T/(g)$ is a regular local
domain of dimension $d$. The surjection of $\mathbf Z_{(p)}$-algebras $T/(g)\to\widehat{A}$ is an
isomorphism, because its kernel is a prime ideal of the domain $T/(g)$
and $\dim \widehat{A}=d=\dim T/(g)$. Hence $\ker(T\to\widehat{A})=(g)$.

The element $p$ is a nonzerodivisor on $T$, and
$T/pT=k[[X_1,\ldots,X_d]]$ is regular.
\Cref{lem:unramified-cotangent} gives
$L_{T/\mathbf Z_{(p)}}\simeq\Omega_{T/\mathbf Z_{(p)}}[0]$ in $D(T)$,
with $\Omega_{T/\mathbf Z_{(p)}}$ flat over $T$. Since $g$ is a regular
parameter, $L_{\widehat A/T}\simeq((g)/(g^2))[1]$ in $D(\widehat A)$
\cite[\stackstag{08SJ}]{Stacks}. The homomorphisms
$\mathbf Z_{(p)}\to T\to\widehat A$ give a distinguished triangle in
$D(\widehat A)$ by \cite[\stackstag{08QX}]{Stacks}:
\[
 (\Omega_{T/\mathbf Z_{(p)}}\otimes_T\widehat A)[0]
 \longrightarrow L_{\widehat A/\mathbf Z_{(p)}}
 \longrightarrow ((g)/(g^2))[1]\longrightarrow
 (\Omega_{T/\mathbf Z_{(p)}}\otimes_T\widehat A)[1].
\]
Since $\Omega_{T/\mathbf Z_{(p)}}$ is flat over $T$ and $(g)/(g^2)$
is free of rank one over $\widehat A$, the cotangent complex
$L_{\widehat A/\mathbf Z_{(p)}}$ has Tor-amplitude in $[-1,0]$.

\emph{Comparison of cotangent complexes.}
The homomorphism of $\mathbf Z_{(p)}$-algebras $\theta:P\to T$ and the
isomorphism of rings $T/(g)\simeq\widehat{A}$ induce
$\widehat{A}$-linear maps
\[
\begin{aligned}
 \psi&:(J/J^2)\otimes_A\widehat A\longrightarrow (g)/(g^2)\simeq\widehat A,\\
 \varphi&:\Omega_{P/\mathbf Z_{(p)}}\otimes_P\widehat A
       \longrightarrow\Omega_{T/\mathbf Z_{(p)}}\otimes_T\widehat A.
\end{aligned}
\]
The $\widehat A$-linear isomorphism $(g)/(g^2)\simeq\widehat A$ sends $g+(g^2)$ to $1$.
If $f\in J$ and $\theta(f)=gb$ for $b\in T$, then
$\psi((f+J^2)\otimes 1)=b+(g)$. This is independent of the choice
of representative because $J^2$ maps to $(g^2)$ and $g$ is a
nonzerodivisor. For $f\in P$, the map $\varphi$ sends $df\otimes1$
to $d(\theta(f))\otimes1$. The formula $d(gb)=b\,dg+g\,db$ gives a
commutative diagram whose rows are complexes of $\widehat A$-modules
in degrees $-1,0$:
\begin{equation}\label{eq:mixed-conormal-comparison}
 \begin{tikzcd}[column sep=large]
 (J/J^2)\otimes_A\widehat{A} \ar[r,"\partial\otimes_A\widehat{A}"] \ar[d,"\psi"'] &
 \Omega_{P/\mathbf Z_{(p)}}\otimes_P\widehat A \ar[d,"\varphi"]\\
 \widehat{A}\ar[r,"q\mapsto q\,dg"'] & \Omega_{T/\mathbf Z_{(p)}}\otimes_T\widehat A.
 \end{tikzcd}
\end{equation}
By the definition of $g$, we have $\psi(c\otimes1)=1$.

We check that \eqref{eq:mixed-conormal-comparison} represents the
first map of the transitivity triangle for $\mathbf Z_{(p)}\to A\to\widehat{A}$.
Let $P'=P[Z_\tau\mid\tau\in T]$ be the polynomial $P$-algebra on
variables indexed by the elements of $T$. The homomorphism $P'\to T$
extending $\theta$ and sending $Z_\tau$ to $\tau$ is surjective.
Let $I$ be its kernel and choose $h\in P'$ mapping to $g$. Then
$\ker(P'\to\widehat{A})=I+(h)$, and $h+I$ is a nonzerodivisor of $P'/I=T$.
We have
\begin{equation}\label{eq:conormal-intersection}
 I\cap(I+(h))^2=I^2+hI .
\end{equation}
Indeed, an element $z\in I\cap(I+(h))^2$ is a sum
$z=z_2+hb+h^2e$ with $z_2\in I^2$, $b\in I$, and $e\in P'$;
reduction modulo $I$ yields $(h+I)^2(e+I)=0$, whence $e\in I$ and
$z\in I^2+hI$. The other inclusion is clear. Since
$(I/I^2)\otimes_T\widehat{A}\simeq I/(I^2+hI)$ as $\widehat A$-modules, there is an exact
sequence of $\widehat{A}$-modules
\begin{equation}\label{eq:marked-conormal-exact}
 0\longrightarrow (I/I^2)\otimes_T\widehat{A}
 \longrightarrow \frac{I+(h)}{(I+(h))^2}
 \longrightarrow (g)/(g^2)\longrightarrow0.
\end{equation}
The inclusion $I\subset I+(h)$ induces the first homomorphism, which is
injective by \eqref{eq:conormal-intersection}. The surjection $P'\to T$
induces the last homomorphism, which sends the class of $h$ to the class of $g$. If $w+hy$, with $w\in I$ and
$y\in P'$, maps to $0$, then $y\in I+hP'$ because $g$ is a
nonzerodivisor of $T$, so $w+hy\in I+(I+(h))^2$; hence the kernel of
the last map is the image of $I$.

The conormal sequence of $T$ over $\mathbf Z_{(p)}$ associated with $P'\to T$
is exact on the left, since the naive cotangent complex represents
$L_{T/\mathbf Z_{(p)}}\simeq\Omega_{T/\mathbf Z_{(p)}}[0]$. Tensoring this short
exact sequence of $T$-modules with $\widehat A$ preserves exactness because
$\Omega_{T/\mathbf Z_{(p)}}$ is flat over $T$.
Together with \eqref{eq:marked-conormal-exact} this gives a diagram
of $\widehat{A}$-modules with exact rows:
\[
\begin{tikzcd}[column sep=small,row sep=large]
0\ar[r]& (I/I^2)\otimes_T\widehat{A}\ar[r]\ar[d,"\sim"]&
(I+(h))/(I+(h))^2\ar[r]\ar[d,"d"]&
(g)/(g^2)\ar[r]\ar[d,"d"]&0\\
0\ar[r]& (I/I^2)\otimes_T\widehat{A}\ar[r]&
\Omega_{P'/\mathbf Z_{(p)}}\otimes_{P'}\widehat{A}\ar[r]&\Omega_{T/\mathbf Z_{(p)}}\otimes_T\widehat A\ar[r]&0 .
\end{tikzcd}
\]
The lower left horizontal map is induced by $f\mapsto df$, and the left
vertical map is the identity. The columns are complexes in degrees $-1,0$.
The middle column is the naive cotangent complex of $\widehat A$ over
$\mathbf Z_{(p)}$ for the presentation $P'\twoheadrightarrow\widehat A$.
Since the left column is acyclic and the rows are exact, projection
onto the right column gives a quasi-isomorphism of complexes of $\widehat A$-modules
\begin{equation}\label{eq:naive-to-residual}
 \bigl[(I+(h))/(I+(h))^2\to\Omega_{P'/\mathbf Z_{(p)}}\otimes_{P'}\widehat{A}\bigr]
 \longrightarrow\bigl[(g)/(g^2)\to \Omega_{T/\mathbf Z_{(p)}}\otimes_T\widehat A\bigr].
\end{equation}

We recall the functoriality of the comparison with the naive cotangent
complex. For a $\mathbf Z_{(p)}$-algebra $B$, let $S_\bullet\to B$ be the standard
simplicial polynomial resolution, with $S_0=\mathbf Z_{(p)}[B]$ (the polynomial algebra on the underlying
set of $B$) and $I_B=\ker(S_0\to B)$. In degree $-1$ the comparison sends
$df\otimes b$ to $b(d_0f-d_1f)\bmod I_B^2$ for $f\in S_1$ and $b\in B$,
where $d_0,d_1:S_1\to S_0$ are the face homomorphisms of $\mathbf Z_{(p)}$-algebras
\cite[\stackstag{08UP}]{Stacks}. The difference $d_0-d_1$ modulo
$I_B^2$ is a $\mathbf Z_{(p)}$-derivation into $I_B/I_B^2$, since the two face maps
agree after augmentation to $B$. The standard resolution is functorial in $B$ \cite[\stackstag{08QL}]{Stacks},
so the comparison is natural in $B$. The comparison induces an isomorphism in $D(B)$ between the naive
cotangent complex and $\tau_{\geq-1}L_{B/\mathbf Z_{(p)}}$
\cite[\stackstag{08R7},\stackstag{08RB},\stackstag{08UP}]{Stacks}.
For arbitrary polynomial presentations, compatibility follows from
\cite[\stackstag{00S1}]{Stacks}: their comparisons with the canonical
presentations commute up to homotopy with maps of presentations.

Since $A\to\widehat A$ is flat, tensoring with $\widehat A$ preserves
these homotopies and computes derived extension of scalars. The inclusion
$P\hookrightarrow P'$ induces a map from the complex
$[(J/J^2)\otimes_A\widehat A\to\Omega_{P/\mathbf Z_{(p)}}\otimes_P\widehat A]$
to the source of \eqref{eq:naive-to-residual}. Its composite with
\eqref{eq:naive-to-residual} is the map in \eqref{eq:mixed-conormal-comparison}.
Both cotangent complexes have Tor-amplitude in $[-1,0]$. By functoriality,
the composite therefore represents the canonical morphism
$L_{A/\mathbf Z_{(p)}}\otimes_A^{\mathbf L}\widehat A\to L_{\widehat A/\mathbf Z_{(p)}}$
in $D(\widehat A)$. By transitivity
\cite[\stackstag{08QX}]{Stacks}, the cone represents $L_{\widehat{A}/A}$.

\emph{Universal injectivity.}
Since $\psi(c\otimes1)=1$, we have
$(J/J^2)\otimes_A\widehat{A}=\widehat{A}(c\otimes1)\oplus\ker\psi$.
For a morphism $u:C_1\to C_2$ of complexes of $\widehat A$-modules, we use the cone
$\operatorname{Cone}(u)^i=C_2^i\oplus C_1^{i+1}$ with differential
$\left(\begin{smallmatrix}d_{C_2}&u\\0&-d_{C_1}\end{smallmatrix}\right)$.
The cone of \eqref{eq:mixed-conormal-comparison} is
\begin{equation}\label{eq:conormal-comparison-cone}
 (J/J^2)\otimes_A\widehat A\xrightarrow{(\psi,-\partial)}
 \widehat A\oplus(\Omega_{P/\mathbf Z_{(p)}}\otimes_P\widehat A)
 \longrightarrow\Omega_{T/\mathbf Z_{(p)}}\otimes_T\widehat A
\end{equation}
in degrees $-2,-1,0$. Here $\partial$ also denotes the map obtained
by tensoring over $A$ with $\widehat A$, and the second arrow sends
$(a,\omega)$ to $a\,dg+\varphi(\omega)$. The element $c\otimes1$ in degree $-2$ maps to
$(1,-\partial(c\otimes1))$, which lies in the kernel of the second differential since
$\varphi(\partial(c\otimes1))=dg$. These two elements generate a
contractible subcomplex. In the quotient complex, the term of degree $-2$ is
$\ker\psi$, and the term of degree $-1$ is isomorphic as a $\widehat A$-module to
$\Omega_{P/\mathbf Z_{(p)}}\otimes_P\widehat A$ by $(a,\omega)\mapsto\omega+a\partial(c\otimes1)$.
The induced differentials are $-\partial|_{\ker\psi}$ and $\varphi$.
Consequently, in $D(\widehat A)$,
\begin{equation}\label{eq:residual-conormal-cone}
 [\ker\psi\xrightarrow{-\partial|_{\ker\psi}}\Omega_{P/\mathbf Z_{(p)}}\otimes_P\widehat A\xrightarrow{\varphi}\Omega_{T/\mathbf Z_{(p)}}\otimes_T\widehat A]
 \simeq L_{\widehat{A}/A}.
\end{equation}
Every term of \eqref{eq:residual-conormal-cone} is flat over
$\widehat A$: $\ker\psi$ is a direct summand of the flat module
$(J/J^2)\otimes_A\widehat A$, the middle term is free, and
$\Omega_{T/\mathbf Z_{(p)}}\otimes_T\widehat A$ is flat. Thus
\eqref{eq:residual-conormal-cone} computes derived tensor products termwise
\cite[\stackstag{064K}]{Stacks}. For every $\widehat A$-module $M$, the
Tor-amplitude of $L_{\widehat A/A}$ gives
\[
 \ker\bigl((\ker\psi)\otimes_{\widehat A} M\longrightarrow
             \Omega_{P/\mathbf Z_{(p)}}\otimes_P M\bigr)
 =H^{-2}(L_{\widehat A/A}\otimes_{\widehat A}^{\mathbf L}M)=0.
\]
Thus $-\partial|_{\ker\psi}$ is a universally injective homomorphism of
$\widehat A$-modules \cite[\stackstag{058I}]{Stacks}.

\emph{Descent of projectivity.}
Let $S$ be a set and $(M_s)_{s\in S}$ a family of $\widehat A$-modules.
Associativity of tensor products gives the commutative square of $\widehat A$-modules
\[
\begin{tikzcd}[column sep=small]
 (\ker\psi)\otimes_{\widehat{A}}\prod_{s\in S} M_s\ar[r]\ar[d,hook]&
 \prod_{s\in S}((\ker\psi)\otimes_{\widehat{A}} M_s)\ar[d,hook]\\
 \Omega_{P/\mathbf Z_{(p)}}\otimes_P\prod_{s\in S} M_s\ar[r,hook]&
 \prod_{s\in S}(\Omega_{P/\mathbf Z_{(p)}}\otimes_P M_s)
\end{tikzcd}
\]
The map $-\partial|_{\ker\psi}$ remains injective after tensoring with
$\prod_{s\in S}M_s$ and with each $M_s$. Thus both vertical arrows
are injective. The lower horizontal arrow is injective because
$\Omega_{P/\mathbf Z_{(p)}}$ is free over $P$. Hence the upper horizontal
arrow is injective, so $\ker\psi$ is
Mittag--Leffler by \cite[\stackstag{059M}]{Stacks}.
Since $P$ is countable, $J/J^2$ is countably generated over $A$;
hence $(J/J^2)\otimes_A\widehat{A}$ and its direct summand $\ker\psi$ are countably
generated over $\widehat{A}$. The $\widehat A$-module $\ker\psi$ is flat, Mittag--Leffler and
countably generated, hence projective by
\cite[\stackstag{059X}; see also \stackstag{05A0}]{Stacks}.

After the faithfully flat base change $A\to\widehat{A}$, the $A$-linear map
$A\to J/J^2$, $1\mapsto c$, is split injective with cokernel $\ker\psi$.
Thus faithful flatness gives injectivity over $A$. The cokernel after
base change is described by the isomorphism of $\widehat A$-modules
\[
 ((J/J^2)/Ac)\otimes_A\widehat{A}\simeq \ker\psi.
\]
By faithfully flat descent of projectivity
\cite[\stackstag{05A6},\stackstag{05A9}]{Stacks}, $(J/J^2)/Ac$ is projective over $A$.
In particular the short exact sequence of $A$-modules
\[
 0\longrightarrow A\xrightarrow{1\mapsto c}J/J^2
 \longrightarrow (J/J^2)/Ac\longrightarrow0
\]
splits over $A$. Projection onto $A$ in the resulting decomposition of
$A$-modules $J/J^2\simeq A\oplus((J/J^2)/Ac)$ gives an $A$-linear
homomorphism $\lambda:J/J^2\to A$ with $\lambda(c)=1$. The decomposition also
proves projectivity of $J/J^2$.

\end{proof}

\Needspace{12\baselineskip}
\section{Deformation to an unramified regular local ring}
\label{sec:parameter-deformation}

\begin{lemma}[Lifting a flat algebra in one parameter]
\label{lem:projective-conormal-parameter-deformation}
Let $B$ be a ring, let $A$ be a noetherian $B$-algebra flat over $B$, and let
$P\twoheadrightarrow A$ be a surjection of $B$-algebras from a
polynomial $B$-algebra, with kernel $J$. Suppose that
\begin{enumerate}
\item the complex $[J/J^2\to\Omega_{P/B}\otimes_P A]$, in degrees
$-1,0$, represents $L_{A/B}$ in $D(A)$;
\item $J/J^2$ is a projective $A$-module.
\end{enumerate}
Let $\lambda:J/J^2\to A$ be an $A$-linear map. There exist a noetherian
$B$-algebra $C$, a nonzerodivisor $t\in C$, an isomorphism of
$B$-algebras $C/tC\simeq A$, and a homomorphism of $B$-algebras
$\sigma:P\to C/t^2C$ lifting $P\to A$, such that $C$ is separated and
complete for $(t)$ and, for every $f\in J$, $\sigma(f)=t\tilde a$ for
every $\tilde a\in C/t^2C$ lifting $\lambda(f+J^2)$. In particular $t$
belongs to the Jacobson radical of $C$.
\end{lemma}

\begin{proof}
\emph{First-order deformation.}
Put $A_1=A$. The surjection $P/J^2\to A$ makes $A$ a $P/J^2$-module.
On the direct sum $(P/J^2)\oplus A$ of abelian groups, define multiplication by
\[
 (r,a)(s,b)=(rs,\overline r\,b+\overline s\,a)
 \qquad(r,s\in P/J^2,\ a,b\in A),
\]
where the bars denote images in $A$. This defines a $B$-algebra with
unit $(1,0)$ and structural ring homomorphism $B\to P/J^2\to (P/J^2)\oplus A$.
The additive subgroup $\{(u,-\lambda(u)):u\in J/J^2\}$ is an ideal:
multiplication of
$(u,-\lambda(u))$ by $(r,a)$ yields
$(ru,-\overline r\lambda(u))=(ru,-\lambda(ru))$ since $\overline u=0$.
Let $A_2$ be the quotient of $(P/J^2)\oplus A$ by this ideal. The
surjective homomorphism of $B$-algebras $A_2\to A$ sending the class of $(r,a)$ to $\overline r$
has a square-zero kernel, which is isomorphic as an $A$-module to $A$ via
\[
 ((J/J^2)\oplus A)/\{(u,-\lambda(u)):u\in J/J^2\}
 \xrightarrow{\sim} A,\qquad [(u,a)]\longmapsto\lambda(u)+a.
\]
Let $t$ be the image of $(0,1)$. Multiplication by $t$ sends the
class of $(r,a)$ to that of $(0,\overline r)$. Thus $t^2=0$, the kernel
of $A_2\to A$ is $tA_2$, and $A_2/tA_2\simeq A$ as $B$-algebras. For
$f\in J$, the composite of $B$-algebra homomorphisms $P\to P/J^2\to A_2$ sends $f$ to the class of $(0,\lambda(f+J^2))$,
which equals $t\tilde a$ for any $\tilde a\in A_2$ mapping to
$\lambda(f+J^2)$ in $A$.

The element $t$ defines a $B[t]/(t^2)$-algebra structure on $A_2$.
Tensoring the short exact sequence of $B[t]/(t^2)$-modules
$0\to(t)\to B[t]/(t^2)\to B\to0$ with $A_2$ over $B[t]/(t^2)$ identifies
$\operatorname{Tor}_1^{B[t]/(t^2)}(B,A_2)$ with the kernel of
$(t)\otimes_{B[t]/(t^2)}A_2\to A_2$. The homomorphism $B\to(t)$,
$b\mapsto bt$, is an isomorphism of $B[t]/(t^2)$-modules, where the
action on $B$ is through $B[t]/(t^2)\to B$. The induced isomorphism
of $A_2$-modules $(t)\otimes_{B[t]/(t^2)}A_2\simeq A_2/tA_2\simeq A$
identifies multiplication with the injection of $A_2$-modules sending
$a\in A$ to the class of $(0,a)$.
Hence $\operatorname{Tor}_1^{B[t]/(t^2)}(B,A_2)=0$. Since
$A_2/tA_2=A$ is flat over $B$, \cite[\stackstag{051C}]{Stacks}
shows that $A_2$ is flat over $B[t]/(t^2)$.

\emph{Induction.}
For an integer $n\geq2$, suppose that $A_n$ is a flat
$B[t]/(t^n)$-algebra
with isomorphisms of $B[t]$-algebras $A_n/t^jA_n\simeq A_j$ for
$1\leq j<n$, compatible with the previous quotient homomorphisms
(recall that $A_1=A$). The square-zero extension of $B$-algebras
$B[t]/(t^{n+1})\to B[t]/(t^n)$ has kernel the ideal $(t^n)$ of
$B[t]/(t^{n+1})$, isomorphic to $B$ as a $B[t]/(t^n)$-module by
$1\mapsto t^n$. Give $A$ its $A_n$-module
structure via $A_n\to A$. For the map of $B[t]/(t^n)$-modules
$(t^n)\to A$, $bt^n\mapsto b\cdot1_A$, we seek a commutative diagram of square-zero extensions, with exact
rows of abelian groups. The middle and right vertical arrows are homomorphisms of $B$-algebras;
the left vertical arrow is $B[t]/(t^n)$-linear:
\[
\begin{tikzcd}[column sep=large]
0\ar[r] & A\ar[r]&
 A_{n+1}\ar[r]&A_n\ar[r]&0\\
0\ar[r] & (t^n)\ar[u,"bt^n\mapsto b" ]\ar[r]&
 B[t]/(t^{n+1})\ar[u,dashed]\ar[r]&B[t]/(t^n)\ar[u]\ar[r]&0 .
\end{tikzcd}
\]
By \cite[\stackstag{08SN},\stackstag{08SP}]{Stacks}, the diagram admits
a solution inducing the specified $A_n$-module structure on the
square-zero kernel if the obstruction class in
$\operatorname{Ext}_{A_n}^2(L_{A_n/(B[t]/(t^n))},A)$ vanishes.
By adjunction for $A_n\to A$ \cite[\stackstag{0GMT}]{Stacks}, this
obstruction group is canonically isomorphic to
$\operatorname{Ext}_A^2(L_{A_n/(B[t]/(t^n))}\otimes_{A_n}^{\mathbf L}A,A)$.
The square of rings
\[
\begin{tikzcd}
 B[t]/(t^n)\ar[r]\ar[d]&A_n\ar[d]\\
 B\ar[r]&A
\end{tikzcd}
\]
is cocartesian in the category of rings, with
$A_n\otimes_{B[t]/(t^n)}^{\mathbf L}B\simeq A$ in $D(B)$ since $A_n$
is flat over $B[t]/(t^n)$. By Tor-independent base change for the cotangent
complex \cite[\stackstag{08QQ}]{Stacks},
$L_{A_n/(B[t]/(t^n))}\otimes_{A_n}^{\mathbf L}A\simeq L_{A/B}$ in $D(A)$.
By hypotheses~(i) and~(ii), $L_{A/B}$ is represented in $D(A)$ by a
complex of projective $A$-modules in degrees $-1,0$. The ordinary Hom
complex into $A[0]$ computes $\mathbf R\operatorname{Hom}_A(L_{A/B},A)$
in $D(A)$ and is concentrated in degrees $0,1$
\cite[\stackstag{064B}]{Stacks}. Thus, as abelian groups,
\[
 \operatorname{Ext}_{A_n}^2(L_{A_n/(B[t]/(t^n))},A)
 \simeq \operatorname{Ext}_A^2(L_{A/B},A)=0.
\]
Choose a solution to the deformation problem: a square-zero extension
of $B$-algebras $A_{n+1}\to A_n$ and a homomorphism of $B$-algebras
$B[t]/(t^{n+1})\to A_{n+1}$.
By commutativity, $t^n$ in $A_{n+1}$ is the image of $1$ under the
injection of $A_{n+1}$-modules $A\hookrightarrow A_{n+1}$. The action
on the kernel factors through $A_{n+1}\to A_n\to A$. If $z\in A_{n+1}$
maps to $b\in A$, then $t^nz$ is the image of $b$ under
$A\hookrightarrow A_{n+1}$. Hence $t^nA_{n+1}=\ker(A_{n+1}\to A_n)$, and the quotient homomorphism
induces isomorphisms of $B[t]$-algebras
\[
 A_{n+1}/t^jA_{n+1}\simeq A_j\qquad(1\leq j\leq n),
\]
compatible with the previous quotient homomorphisms, since
$t^nA_{n+1}\subseteq t^jA_{n+1}$ for $j\leq n$.

Tensoring the short exact sequence of $B[t]/(t^{n+1})$-modules
$0\to(t^n)\to B[t]/(t^{n+1})\to B[t]/(t^n)\to0$ with $A_{n+1}$,
the multiplication map
$(t^n)\otimes_{B[t]/(t^{n+1})}A_{n+1}\to A_{n+1}$ is injective: the
isomorphism of $A_{n+1}$-modules
\[
 (t^n)\otimes_{B[t]/(t^{n+1})}A_{n+1}\simeq A_{n+1}/tA_{n+1}\simeq A
\]
sending $t^n\otimes z$ to the image of $z$ in $A$ identifies the map with
the inclusion $A\hookrightarrow A_{n+1}$. The long exact sequence of Tor
groups gives
$\operatorname{Tor}_1^{B[t]/(t^{n+1})}(B[t]/(t^n),A_{n+1})=0$.
The quotient $A_n$ is flat over $B[t]/(t^n)$, so
\cite[\stackstag{051C}]{Stacks} implies that $A_{n+1}$ is flat over
$B[t]/(t^{n+1})$. This completes the induction.

\emph{The inverse limit.}
Let $C=\varprojlim_n A_n$ in the category of $B[t]$-algebras and let
$t\in C$ be the element defined by the compatible images of the variable
$t$ in the $A_n$. Since the transition homomorphisms are surjective,
so is each homomorphism $C\to A_j$. For $0\leq j<n$, the injective homomorphism of $B[t]/(t^n)$-modules
$B[t]/(t^{n-j})\to B[t]/(t^n)$, $\bar a\mapsto t^ja$, induces by
flatness of $A_n$ an isomorphism of $A_n$-modules
\[
 A_{n-j}\simeq A_n/t^{n-j}A_n\xrightarrow[\sim]{t^j}t^jA_n.
\]
These $A_n$-linear isomorphisms commute with reduction in $n$.
Fix $j\geq1$ and take $a=(a_n)_n\in\ker(C\to A_j)$.
For $n>j$ there is a unique $b_{n-j}\in A_{n-j}$ mapping to $a_n$ under
multiplication by $t^j$, since $a_n\in t^jA_n$. Compatibility with reduction makes $b=(b_m)_{m\geq1}$ an element of $C$, and
$t^jb=a$: at level $n>j$ by the choice of $b_{n-j}$, and at level
$n\leq j$ because $a_n=0$ and $t^j=0$ in $A_n$. Consequently
\begin{equation}\label{eq:parameter-limit-quotients}
 \ker(C\to A_j)=t^jC,\qquad C/t^jC\simeq A_j.
\end{equation}
The isomorphisms of $B[t]$-algebras in \eqref{eq:parameter-limit-quotients}
are induced by $C\to A_j$.\footnote{For the more general result for modules,
without flatness, see \cite[\stackstag{09B8}]{Stacks}.} Hence $C\simeq\varprojlim_jC/t^jC$ as rings, that is, $C$ is separated and complete
for $(t)$. Since $C/tC\simeq A$ is noetherian and $(t)$ is finitely
generated, $C$ is noetherian by \cite[\stackstag{05GH}]{Stacks}.
Let $a=(a_n)_n\in C$ with $ta=0$. For $n\geq2$, flatness of $A_n$ over
$B[t]/(t^n)$ and exactness of
$B[t]/(t^n)\xrightarrow{t^{n-1}}B[t]/(t^n)\xrightarrow{t}B[t]/(t^n)$ give
$a_n\in t^{n-1}A_n=\ker(A_n\to A_{n-1})$, so $a_{n-1}=0$. Hence $a=0$,
and $t$ is a nonzerodivisor.
For every $x\in C$, the series $\sum_{r\geq0}(tx)^r$ converges in
$C$ and is inverse to $1-tx$, so $t$ belongs to the Jacobson
radical of $C$ \cite[\stackstag{0AME}]{Stacks}.
Finally, take $\sigma$ to be the composite $P\to A_2\xrightarrow{\sim} C/t^2C$,
where the second map is inverse to \eqref{eq:parameter-limit-quotients}
for $j=2$.
\end{proof}

\begin{lemma}[An unramified ambient ring]
\label{lem:unramified-ambient-ring}
Let \((A,\mathfrak m_A)\) be a countable noetherian regular local ring
of mixed characteristic \((0,p)\). There exist an unramified noetherian
regular local \(\mathbf Z_{(p)}\)-algebra \((C,\mathfrak m_C)\), a regular parameter
\(t\) of \(C\), and an isomorphism of \(\mathbf Z_{(p)}\)-algebras \(C/tC\simeq A\).
If \(A\) is ramified, they can be chosen so that
\(p-t\in\mathfrak m_C^2\).
\end{lemma}

\begin{proof}
If $A$ is unramified, take $C=A[U]_{(\mathfrak m_A,U)}$, where $U$ is
an indeterminate, and take $t=U$. Evaluation at $U=0$ induces an
isomorphism of $A$-algebras $C/UC\simeq A$. The ring $C$ is regular
local of dimension $\dim A+1$, and $p,U$ are part of a regular system
of parameters of $C$.

Assume now that $A$ is ramified. As $A$ is a domain of characteristic
zero, it is torsion-free, hence flat over the discrete valuation ring
$\mathbf Z_{(p)}$. Put $d=\dim A$ and choose $x_1,\ldots,x_d$, the elements
$a_{ij}\in A$ ($1\leq i,j\leq d$), and $P$, $J$, $c$ as in
\cref{lem:projective-mixed-conormal}. Let $\lambda:J/J^2\to A$ be
an $A$-linear map with $\lambda(c)=1$. By
\cref{lem:projective-mixed-conormal}, the hypotheses of
\cref{lem:projective-conormal-parameter-deformation} hold for $B=\mathbf Z_{(p)}$.
We obtain a noetherian $\mathbf Z_{(p)}$-algebra $C$, a nonzerodivisor $t$ in the
Jacobson radical of $C$, an isomorphism of $\mathbf Z_{(p)}$-algebras $C/tC\simeq A$, and a
homomorphism of $\mathbf Z_{(p)}$-algebras $\sigma:P\to C/t^2C$ lifting
$P\to A$. Since $\lambda(c)=1$, we have
$\sigma(p-\sum_{i,j}Y_{ij}X_iX_j)=t$.
As $t$ belongs to the Jacobson radical of $C$ and $C/tC\simeq A$ is
local, $C$ is local with maximal ideal $\mathfrak m_C$ the inverse
image of $\mathfrak m_A$. Since $C/tC\simeq A$, the ring $C$ has
characteristic zero and $C/\mathfrak m_C$ has characteristic $p$.
For $1\leq i,j\leq d$, choose $\tilde x_i,\tilde a_{ij}\in C$ whose
images in $C/t^2C$ are $\sigma(X_i),\sigma(Y_{ij})$, respectively. Then
\[
 p-t-\sum_{i,j=1}^d\tilde a_{ij}\tilde x_i\tilde x_j\in t^2C
 \qquad\text{and}\qquad \tilde x_i\in\mathfrak m_C\quad(1\leq i\leq d),
\]
because $\tilde x_i$ maps to $x_i\in\mathfrak m_A$. Hence
$p-t\in\mathfrak m_C^2$.

Since $t$ is a nonzerodivisor and $C/tC\simeq A$, the
sequence $t,\tilde x_1,\ldots,\tilde x_d$ is regular and generates
$\mathfrak m_C$. By the dimension formula for the quotient by a
nonzerodivisor \cite[\stackstag{00KW}]{Stacks}, $\dim C=d+1$. Thus $C$
is regular local, and $t$ is a regular parameter of $C$. Since $p-t\in\mathfrak m_C^2$, also
$p\notin\mathfrak m_C^2$, that is, $C$ is unramified.
\end{proof}

\section{Proof of the main theorem}
\label{sec:finite-presentations}

\begin{proof}[Proof of \cref{thm:unrestricted-swan-approximation}]
\emph{Rings containing a field.}
The case where $A$ contains a field is due to Popescu
\cite[Theorem~(3.1)(ii)]{Popescu89}. Let $k_0$ be the prime field of $A$.
Since $k_0$ is perfect, $k_0\to A$ is regular
\cite[\stackstag{0381}, \stackstag{07BZ}]{Stacks}. Thus $A$ is a filtered
colimit of smooth $k_0$-algebras $A_i$ of finite type
\cite[\stackstag{07GC}]{Stacks}.\footnote{See also the Lean~4 formalisations of
\href{https://github.com/google-deepmind/formal-papers/blob/91adefe6461210c45db016e24d90cbff62062886/PaperLib/AlgebraicGeometry/ResolutionOfSingularities/NeronPopescu.lean\#L805-L808}{general N\'eron desingularisation}
and \href{https://github.com/google-deepmind/formal-papers/blob/91adefe6461210c45db016e24d90cbff62062886/PaperLib/AlgebraicGeometry/ResolutionOfSingularities/NeronPopescu.lean\#L842-L845}{its corollary for regular local algebras over a perfect field}
in Google DeepMind's PaperLib (commit \texttt{91adefe}, 5 December 2026).}
Let $\mathfrak q_i$ be the inverse image of $\mathfrak m_A$ under the
homomorphism of $k_0$-algebras $A_i\to A$.
The rings $(A_i)_{\mathfrak q_i}$ are regular local
\cite[\stackstag{00TT}]{Stacks} and form a filtered system with local
transition and structure homomorphisms. Since every element of
$A_i\setminus\mathfrak q_i$ maps to a unit of $A$, the canonical
homomorphism of $k_0$-algebras
\[
 \varinjlim_i(A_i)_{\mathfrak q_i}\longrightarrow A
\]
is an isomorphism. A $k_0$-algebra of finite type is of finite type over
$\mathbf Z$ if $k_0=\mathbf F_p$ for a prime $p$, and is a localisation
of a $\mathbf Z$-algebra of finite type if $k_0=\mathbf Q$.
By \cite[\stackstag{0032}]{Stacks} the system can be indexed by a directed set.

\emph{Mixed characteristic.}
Suppose that $A$ contains no field. Then the domain $A$ has
characteristic zero, and its residue field has characteristic $p>0$,
since otherwise every nonzero integer would be a unit of $A$ and $A$
would contain $\mathbf Q$. Thus $A$ has mixed characteristic $(0,p)$
and the canonical homomorphism $\mathbf Z_{(p)}\to A$ is local.

Let $E=\mathbf Z_{(p)}[U_1,\ldots,U_s]/(f_1,\ldots,f_b)$ be a
finitely presented $\mathbf Z_{(p)}$-algebra, where $s,b$ are nonnegative integers and
$f_j\in\mathbf Z_{(p)}[U_1,\ldots,U_s]$ for $1\leq j\leq b$. Let
$\rho:E\to A$ be a homomorphism of $\mathbf Z_{(p)}$-algebras.
We construct a factorisation in the category of $\mathbf Z_{(p)}$-algebras
\begin{equation}\label{eq:swan-finite-factorisation}
 \begin{tikzcd}[column sep=large]
 E\ar[r,"\rho"]\ar[dr,dashed]&A\\
 & A'\ar[u,dashed,"\mathrm{local}"']
 \end{tikzcd}
\end{equation}
with $A'$ regular local essentially of finite type over $\mathbf Z_{(p)}$.
By \cref{lem:small-regular-local-subrings}, the finite set of images
of the $U_i$ is contained in a countable regular local subring
$A_0\subseteq A$, with local inclusion. The ring $A_0$ has mixed
characteristic $(0,p)$ and contains $\mathbf Z_{(p)}$, since it contains
the integers and every integer prime to $p$ is a unit of $A_0$ by
locality of the inclusion. Since $A_0\to A$ is injective, the relations
$f_j$ already vanish in $A_0$, and $\rho$ factors through $A_0$ as a
homomorphism of $\mathbf Z_{(p)}$-algebras. Since $A_0\to A$ is local,
it suffices to construct the factorisation for countable $A$.

Assume that $A$ is countable, and let $C$ and $t$ be as in
\cref{lem:unramified-ambient-ring}. Following Popescu
\cite[Lemma~(3.2)]{Popescu89}, we first approximate $C$ and then pass
to the quotient by $t$. Since $C$ is a domain and has mixed
characteristic $(0,p)$, it is torsion-free, hence flat, over
$\mathbf Z_{(p)}$. The generic fibre $C[1/p]$ is regular by localisation,
and the closed fibre $C/pC$ is regular because $p$ is a regular parameter
of $C$. Since $\mathbf Q$ and $\mathbf F_p$ are perfect, both fibres are
geometrically regular \cite[\stackstag{0381}]{Stacks}, and $\mathbf Z_{(p)}\to C$ is regular (see also
\cite[Lemma~(3.4)]{Popescu89}).
For $1\leq i\leq s$, choose $u_i\in C$ such that $u_i$ maps to
$\rho(U_i)$ under $C\twoheadrightarrow A$. For $1\leq j\leq b$ we have
$f_j(u_1,\ldots,u_s)\in tC$, so choose $w_j\in C$ with
$f_j(u_1,\ldots,u_s)=tw_j$. Let $W_1,\ldots,W_b,T$ be new variables
and set
\[
 E^+=\mathbf Z_{(p)}[U_1,\ldots,U_s,W_1,\ldots,W_b,T]/
      (f_j-TW_j)_{1\leq j\leq b}.
\]
The assignments $U_i\mapsto u_i$, $W_j\mapsto w_j$ and $T\mapsto t$
define a homomorphism of $\mathbf Z_{(p)}$-algebras $E^+\to C$.
By general N\'eron desingularisation
\cite[\stackstag{07GC}]{Stacks}, $C$ is a filtered colimit of smooth
$\mathbf Z_{(p)}$-algebras of finite type, indexed by a directed set by
\cite[\stackstag{0032}]{Stacks}. Since $E^+$ is finitely presented, the homomorphism of $\mathbf Z_{(p)}$-algebras $E^+\to C$ factors through
one such algebra $D$
\cite[\stackstag{00QO}]{Stacks}. Denote by $t_0\in D$ the image of
$T$. Let $\mathfrak q$ be the inverse image of $\mathfrak m_C$ under
$D\to C$. The ring $D_{\mathfrak q}$ is regular local, since $D$ is
smooth over the regular ring $\mathbf Z_{(p)}$
\cite[\stackstag{07NF}]{Stacks}. Every $s\in D\setminus\mathfrak q$
maps to a unit in $C$, so $D\to C$ extends uniquely to $D_{\mathfrak q}\to C$
\cite[\stackstag{00CP}]{Stacks}. A fraction $d/s$ maps into $\mathfrak m_C$
exactly when $d\in\mathfrak q$, so this extension is local.
Hence $t_0\in\mathfrak qD_{\mathfrak q}$, and
$t_0\notin(\mathfrak qD_{\mathfrak q})^2$ because its image $t$ does not
lie in $\mathfrak m_C^2$. Thus $t_0$ is a regular parameter of
$D_{\mathfrak q}$, and $A'=D_{\mathfrak q}/t_0D_{\mathfrak q}$ is regular
local essentially of finite type over $\mathbf Z_{(p)}$. Taking the
quotients of $E^+$, $D_{\mathfrak q}$ and $C$ by $T$, $t_0$ and $t$,
respectively, gives two cocartesian squares of $\mathbf Z_{(p)}$-algebras
\[
 \begin{tikzcd}[column sep=large,row sep=small]
 E^+\ar[r]\ar[d,two heads] &
 D_{\mathfrak q}\ar[r,"\mathrm{local}"]\ar[d,two heads] &
 C\ar[d,two heads]\\
 E^+/TE^+\ar[r] & A'\ar[r,"\mathrm{local}"'] & A\rlap{.}
 \end{tikzcd}
\]
The map $A'\to A$ is local because $D_{\mathfrak q}\to C$ is local.
Under the canonical isomorphism $E^+/TE^+\simeq E[W_1,\ldots,W_b]$,
the bottom composite sends $U_i$ to $\rho(U_i)$. Its restriction to
$E$ gives the factorisation
\eqref{eq:swan-finite-factorisation}.

\emph{From factorisations to a filtered colimit.}
Composing with $A_0\hookrightarrow A$ gives \eqref{eq:swan-finite-factorisation}
for the original mixed-characteristic ring $A$. We adapt
\cite[Lemma~(3.3), p.~125]{Popescu89} to local structure maps
(compare \cite[\stackstag{0BUF}]{Stacks}).
Define a category $\mathcal R_A$ as follows. An object is a pair
$(R,\rho_R)$, where $R$ is a regular local ring essentially of finite
type over $\mathbf Z_{(p)}$ and $\rho_R:R\to A$ is a local map of
$\mathbf Z_{(p)}$-algebras. A morphism $(R_1,\rho_{R_1})\to(R_2,\rho_{R_2})$
is a $\mathbf Z_{(p)}$-algebra map $\varphi:R_1\to R_2$ such that
$\rho_{R_2}\circ\varphi=\rho_{R_1}$. It is local since
$\varphi^{-1}(\mathfrak m_{R_2})=(\rho_{R_2}\circ\varphi)^{-1}(\mathfrak m_A)=\mathfrak m_{R_1}$.
Write $R=S^{-1}R^{\mathrm{ft}}$ for a finite type $\mathbf Z_{(p)}$-algebra
$R^{\mathrm{ft}}$, which is finitely presented since $\mathbf Z_{(p)}$
is noetherian \cite[\stackstag{00FP}(3)]{Stacks}. Let
$\lambda_R:R^{\mathrm{ft}}\to R$ be the localisation map and set
$\mathfrak q_R=(\rho_R\lambda_R)^{-1}(\mathfrak m_A)=\lambda_R^{-1}(\mathfrak m_R)$.
Then $S$ is contained in $R^{\mathrm{ft}}\setminus\mathfrak q_R$, and
every element of this complement maps to a unit in $R$. The universal
property of localisation gives mutually inverse maps between $R$ and
$(R^{\mathrm{ft}})_{\mathfrak q_R}$ over $R^{\mathrm{ft}}$
\cite[\stackstag{00CP}]{Stacks}. Up to isomorphism, each object of $\mathcal R_A$
is given by a finite presentation over $\mathbf Z_{(p)}$, a prime of the
presented algebra, and a map from its localisation at that prime to $A$.
These triples form a set. We therefore take colimits over a small skeleton
and fix such a presentation for each of its objects.

Let $u:A'\to A$ be as in \eqref{eq:swan-finite-factorisation} and let
$v:R^{\mathrm{ft}}\to A'$ be a homomorphism of $\mathbf Z_{(p)}$-algebras
with $uv=\rho_R\lambda_R$. Since $u$ is local,
$u^{-1}(\mathfrak m_A)=\mathfrak m_{A'}$
\cite[\stackstag{07BJ}]{Stacks}. Hence
\[
 v^{-1}(\mathfrak m_{A'})=(uv)^{-1}(\mathfrak m_A)=\mathfrak q_R.
\]
Thus $v(s)$ is a unit of $A'$ for every $s\notin\mathfrak q_R$.
The universal property of localisation \cite[\stackstag{00CP}]{Stacks}
gives a unique extension $\bar v:R\to A'$, with $\bar v(z/s)=v(z)v(s)^{-1}$.
Both $u\bar v$ and $\rho_R$ extend $uv$ to $R$, so $u\bar v=\rho_R$.
In particular,
$\bar v^{-1}(\mathfrak m_{A'})=\rho_R^{-1}(\mathfrak m_A)=\mathfrak m_R$,
and $\bar v$ is a morphism of $\mathcal R_A$.

For finitely many $x_1,\ldots,x_r\in\ker\rho_R$ there
is a single morphism $R\to A'$ over $A$ sending them all to zero.
Indeed, write $x_i=z_i/s_i$ with $z_i\in R^{\mathrm{ft}}$ and
$s_i\in R^{\mathrm{ft}}\setminus\mathfrak q_R$. All $z_i$ map to zero
in $A$. The quotient $R^{\mathrm{ft}}/(z_1,\ldots,z_r)$ is finitely
presented, so its map to $A$ factors by \eqref{eq:swan-finite-factorisation}.
The extension $R\to A'$ sends each $z_i$ to zero and each $s_i$ to a unit.

We verify the three conditions for $\mathcal R_A$ to be filtered
\cite[\stackstag{002V}]{Stacks}. It contains $(\mathbf Z_{(p)},\mathbf Z_{(p)}\to A)$.
Given objects $(R_1,\rho_{R_1})$ and $(R_2,\rho_{R_2})$, the two
structure maps induce a map
$R_1^{\mathrm{ft}}\otimes_{\mathbf Z_{(p)}}R_2^{\mathrm{ft}}\to A$.
The generators and relations of the two factors present their tensor
product. By \eqref{eq:swan-finite-factorisation}, the map factors
through some $A'$. Extending the two maps $R_i^{\mathrm{ft}}\to A'$
gives morphisms $R_i\to A'$.

Given morphisms
$\varphi_1,\varphi_2:R_1\rightrightarrows R_2$, let $y_1,\ldots,y_r$
generate $R_1^{\mathrm{ft}}$ as a $\mathbf Z_{(p)}$-algebra. The $r$
differences $\varphi_1(\lambda_{R_1}(y_i))-\varphi_2(\lambda_{R_1}(y_i))$
belong to $\ker\rho_{R_2}$ because
$\rho_{R_2}\circ\varphi_1=\rho_{R_2}\circ\varphi_2$.
Choose a morphism $\chi:R_2\to A'$ over $A$ sending all these
differences to zero. Then $\chi\circ\varphi_1$ and $\chi\circ\varphi_2$
agree on the image of $R_1^{\mathrm{ft}}$ in $R_1$, hence on $R_1$
by the uniqueness of extension through localisation. Hence $\mathcal R_A$ is filtered.

Let $a\in A$. Apply \eqref{eq:swan-finite-factorisation} to the map
$\mathbf Z_{(p)}[U]\to A$ sending $U$ to $a$. The image of $U$ in $A'$
maps to $a$, so the canonical map $\varinjlim_{\mathcal R_A}R\to A$
is surjective. Every element of this
filtered colimit is represented by some $x\in R$
\cite[\stackstag{04AX}, \stackstag{007N}]{Stacks}. If $\rho_R(x)=0$,
the construction above gives a morphism $R\to A'$ sending $x$ to
zero, so its class in the colimit vanishes. This proves injectivity.
By \cite[\stackstag{0032}]{Stacks} there is a cofinal functor from a
directed set to the chosen skeleton. The resulting system has the
same colimit and its transition and structure maps are local. Finally,
let $B\subset R^{\mathrm{ft}}$ be the $\mathbf Z$-subalgebra generated by
a finite set of $\mathbf Z_{(p)}$-algebra generators of $R^{\mathrm{ft}}$.
Then $R^{\mathrm{ft}}=(\mathbf Z\setminus(p))^{-1}B$, so
$R\simeq B_{\mathfrak q_R\cap B}$ by transitivity of localisation
\cite[\stackstag{02C6}]{Stacks}. Thus $R$ is essentially of finite type
over $\mathbf Z$.
\end{proof}

We recover
\cite[\stmtlink{https://content.algebraicgeometry.nl/2019-6/2019-6-030.pdf\#page=11}{Corollary~3.10, p.~726}]{Popescu19}.

\begin{corollary}[Approximation by excellent regular local rings]
\label{cor:excellent-regular-approximation}
Every noetherian regular local ring is a filtered colimit of excellent
regular local rings, with local transition and structure maps.
\end{corollary}
\begin{proof}
The rings $A_i$ of \cref{thm:unrestricted-swan-approximation} are excellent, since $\mathbf Z$ is excellent and algebras of finite type over excellent rings and their localisations are excellent \cite[\stackstag{07QW},\stackstag{07QU}]{Stacks}.
\end{proof}

\Needspace{11\baselineskip}
\section{Acknowledgements and AI disclosure}\label{sec:ai}

\medskip\noindent\textbf{Acknowledgements.}
I thank K\k{e}stutis \v{C}esnavi\v{c}ius for drawing my attention
to gaps in \cite[Theorem~3.8]{Popescu19}.
I thank Morten L\"uders for helpful comments on an earlier draft of this paper.
This research was supported
in part by the French National Research Agency (ANR) under project
DAG-ARTS (\href{https://anr.fr/Projet-ANR-24-CE40-4098}{ANR-24-CE40-4098}).

\medskip\noindent\textbf{AI disclosure.}

The text is primarily AI-generated. It took less than 3 hours of prompting for GPT Astra 6.2 to find the main idea and draft the paper, then it took me about 25 hours to check line-by-line the proof, revise the introduction, notations and bibliography.

\end{document}